\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,top=26mm,bottom=28mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={An Unconditional Local One-Third Bound Toward Reed's Conjecture for All Graphs},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Graph coloring, Reed's conjecture, chromatic number, clique number, exchange trees, Lovasz local lemma}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}

\title{An Unconditional Local One-Third Bound Toward Reed's Conjecture for All Graphs}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
For every nonempty finite simple graph \(G\) we prove
\[
  \chi(G)
  \le \max_{v \in V(G)} \left\lceil \frac{2\bigl(d(v) + 1 + \lfloor \omega(v)/2 \rfloor\bigr)}{3} \right\rceil
  \le \left\lceil \frac{2(\Delta(G) + 1) + \omega(G)}{3} \right\rceil,
\]
where \(d(v)\) is the degree of \(v\) and \(\omega(v)\) the largest clique size at \(v\). A two-color exchange cycle of length \(2m+1\) adds \(2m\) omissions, yet clique bounds permit pentagon columns of weight five. The missing vertex identifies a branch; excess forces weight into all \(2m\) child branches. Capping subtree masses at one gives a telescoping excess bound with sharp abstract coefficient \(3\).

On \(C_5[K_m]\) with \(k=\lceil(3-\varepsilon)m\rceil\) colors and fixed \(\varepsilon\in[0,1/2]\), finite bounds locate the greedy-test cutoff \(x_*\in(0.177601,0.177602)\) after independent uniform proposals. Success is exponentially unlikely above it for every retention rule; below it some rule succeeds with high probability. At the one-third palette the asymmetric LLL product test for these vertex events fails when all five bags are sufficiently large dependency cliques.
\end{abstract}

\section{Introduction}\label{sec:intro}

Reed's conjecture predicts a saving of half the gap between the greedy bound and the clique number, rounded down. Murff and Arsiwalla obtain a quarter by counting two-color exchanges one component at a time. We obtain a third by counting the exchange targets together in one tree.

Our graphs are finite, undirected and simple. A proper \(k\)-coloring assigns colors from \(\{1,\dots,k\}\) to the vertices, with adjacent vertices colored differently. The chromatic number \(\chi(G)\) is the least such \(k\). At \(v \in V(G)\) the two quantities of interest are the degree \(d_G(v)\) (or \(d(v)\) when \(G\) is clear) and the largest order \(\omega(v)\) of a clique through \(v\). Their maxima \(\Delta(G) = \max_{v \in V(G)} d_G(v)\) and \(\omega(G) = \max_{v \in V(G)} \omega(v)\) need not occur at the same vertex. We set \(\chi(\emptyset) = \Delta(\emptyset) = \omega(\emptyset) = 0\). For \(S \subseteq V(G)\), we write \(G[S]\) for the subgraph induced by \(S\) and, given weights \(q : V(G) \to \mathbb{R}\), put \(q(S) = \sum_{v \in S} q(v)\).

Reed \cite{Reed1998} conjectured that every graph \(G\) satisfies
\begin{equation}\label{eq:reed}
  \chi(G) \le \left\lceil \frac{\Delta(G) + 1 + \omega(G)}{2} \right\rceil,
\end{equation}
and King \cite[Conjecture~2.2]{King2009} proposed the following local strengthening for nonempty graphs:
\begin{equation}\label{eq:king-local}
  \chi(G) \le \max_{v \in V(G)} \left\lceil \frac{d(v) + 1 + \omega(v)}{2} \right\rceil.
\end{equation}
Writing \(D = \Delta(G) + 1\) and \(g = D - \omega(G)\), an \(\varepsilon\)-approximation toward \eqref{eq:reed} takes the form
\[
  \chi(G) \le \lceil (1 - \varepsilon)D + \varepsilon \omega(G) \rceil = D - \lfloor \varepsilon g \rfloor.
\]
The obstruction to obtaining \(\varepsilon=1/3\) from individual column bounds is visible on a pentagon with each vertex replaced by a clique. All five consecutive pairs can attain the same clique bound at once. The following weighted criterion needs no restriction on the degree.

\begin{theorem}[Weighted criterion]\label{thm:weighted}
Let \(G\) be a finite simple graph and let \(k \ge 2\) be an integer. Set
\[
  w(v) = \lfloor 3k/2 \rfloor - d_G(v) \qquad \text{for } v \in V(G).
\]
If \(w(v) \ge 1\) for every \(v \in V(G)\) and
\begin{equation}\label{eq:clique-test}
  \sum_{v \in Q} \frac{1}{w(v) - 1/3} \le 2
  \qquad \text{for every clique } Q \text{ of } G,
\end{equation}
then \(\chi(G) \le k\).
\end{theorem}

\begin{corollary}[Unconditional local and global one-third bounds]\label{cor:local-global}
For every nonempty finite simple graph \(G\),
\begin{equation}\label{eq:local-global}
\begin{aligned}
  \chi(G)
  &\le \max_{v \in V(G)} \left\lceil \frac{2\bigl(d_G(v) + 1 + \lfloor \omega(v)/2 \rfloor\bigr)}{3} \right\rceil \\
  &\le \max_{v \in V(G)} \left\lceil \frac{2(d_G(v) + 1) + \omega(v)}{3} \right\rceil
  \le \left\lceil \frac{2(\Delta(G) + 1) + \omega(G)}{3} \right\rceil.
\end{aligned}
\end{equation}
In particular, \(\chi(G) \le \lceil \frac{2}{3}(\Delta(G)+1) + \frac{1}{3}\omega(G) \rceil\) holds for all finite simple graphs \(G\), with no lower bound on \(\Delta(G)\).
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:local-global} from Theorem~\ref{thm:weighted}]
For nonempty \(G\), the first maximum \(k\) in \eqref{eq:local-global} accounts for the parity of the local clique number. If \(G\) is edgeless, then \(\chi(G) = 1 = k\). Otherwise \(\Delta(G) \ge 1\) and \(\omega(G) \ge 2\), so \(k \ge 2\). At each \(v \in V(G)\) the definition of \(k\) gives
\[
  \frac{3k}{2} \ge d_G(v) + 1 + \lfloor \omega(v)/2 \rfloor.
\]
Since the right-hand side is an integer, taking floors yields \(w(v) = \lfloor 3k/2 \rfloor - d_G(v) \ge 1 + \lfloor \omega(v)/2 \rfloor \ge 1\). Using \(\lfloor \omega(v)/2 \rfloor \ge (\omega(v) - 1)/2\), we obtain
\[
  w(v) - \frac{1}{3} \ge \frac{\omega(v)}{2} + \frac{1}{6} > \frac{\omega(v)}{2}.
\]
For any nonempty clique \(Q\) of \(G\) and any \(v \in Q\), we have \(\omega(v) \ge |Q|\), so \((w(v) - 1/3)^{-1} \le 2/|Q|\). Summing over \(v \in Q\) verifies \eqref{eq:clique-test}, and Theorem~\ref{thm:weighted} yields \(\chi(G) \le k\). The remaining inequalities in \eqref{eq:local-global} follow from \(2\lfloor \omega(v)/2 \rfloor \le \omega(v)\) and maximizing \(d_G(v)\) and \(\omega(v)\) separately. The global bound also holds trivially on the empty graph.
\end{proof}

For fixed \(D\) and \(\omega=\omega(G)\), the sharper global expression is
\[
  \lceil 2(D+\lfloor\omega/2\rfloor)/3\rceil
   = D-\lfloor(g+(\omega\bmod 2))/3\rfloor.
\]
It saves one further color precisely when \(\omega\) is odd and \(g\equiv 2\pmod 3\).

\newpage
\subsection{The incidence count}

In a putative counterexample to Theorem~\ref{thm:weighted}, the tree records partial colorings, each missing one vertex. Its incidence matrix has a row for each recorded omission \(y\in R\) and a column for each selected two-color component labeled \(A\). Each exchange target at \(y\) contributes \(q(y)=1/(w(y)-1/3)\) to its column. Each row has at least \(w(y)\) targets; each column on a cycle of length \(2m_A+1\) introduces \(2m_A\) omissions. Thus for the total weight \(I\) we have
\[
  I\ge |R|+q(R)/3,\qquad \sum_A 2m_A=|R|-1.
\]
If each column weighed at most \(2m_A\), we would be done. But five classes of weight one on a pentagon satisfy all consecutive clique bounds and give weight five for four omissions.

The missing cycle vertex tells us which branch contains the omission. Excess forces weight into every child subtree. Even for nested subtrees, truncating their masses at one lets the internal terms cancel. Lemma~\ref{lem:excess} bounds the \emph{sum} of the excesses by \(q(R)/3\), still one unit short of what the rows require.

Sections~\ref{sec:minstates} through~\ref{sec:cliques} give the two-color specialization of Murff and Arsiwalla's exchange and comparison argument \cite[\S\S 3--5]{MurffArsiwalla2026}, including the further exchange in their Lemma~4.4. We give full proofs; no recent preprint is needed as a premise. Section~\ref{sec:branch} proves the tree inequality used in Section~\ref{sec:closing}. The pentagon reappears in Section~\ref{sec:obstruction}, where we ask how many repeated colors a single round of proposals can supply.

\subsection{Related bounds}\label{subsec:prior}

For Reed's conjecture and his positive-\(\varepsilon\) bound \cite{Reed1998}, see King and Reed \cite[Conjecture~1 and Theorem~2]{KingReed2016}. The dense-case gap \(1/70{,}000{,}000\) in \cite[Theorem~6.3]{BPP2022} is not the general convex coefficient. The \(0.119\) estimate in Table~\ref{tab:comparison} uses a sparsity claim attributed in \cite[\S 3.2]{HJK2022} to Delcourt and Postle \cite{DelcourtPostle2017}, who announce \(1/13\) for lists at large degree.

\begin{table}[ht]
\centering
\caption{Selected coefficients for sufficiently large maximum degree.}\label{tab:comparison}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Source & \(\varepsilon\) & Qualification \\
\midrule
Bonamy, Perrett and Postle \cite{BPP2022} & \(1/26\) & Theorem 1.7 \\
Hurley et al.\ \cite{HJK2022} & \(0.113\) & Remark 3.1 \\
Hurley et al.\ \cite{HJK2022} & \(0.119\) & Theorems 1.10 and 3.2 \\
Correia \cite{Correia2026} & \(3661/25000\) & Preprint, Theorem 2 \\
\bottomrule
\end{tabular}
\end{table}

Edwards and King \cite[Conjecture~3]{EdwardsKing2013} propose a superlocal version based on adjacent vertices. In list coloring, Kelly and Postle \cite[Theorem~1.7]{KellyPostle2020} require large \(\Delta\) and lists of size at least both \(\omega(v)+(\log\Delta)^{10}\) and \((1-1/330)(d(v)+1)+\omega(v)/330\) at each vertex. The draft of Cheng, Ding and Jiang \cite[Theorem~1]{ChengDingJiang2026} gives an additive list bound \((\Delta+\omega)/2+O(n^{2/3})\) in the order \(n\). The coefficient \(1/3\) in De Meyer et al.\ \cite[Conjecture~2]{DeMeyer2025} concerns connectivity of colorings under Kempe changes.

For graphs with a doubly critical edge \(uv\), that is, \(\chi(G-\{u,v\})=\chi(G)-2\), Rabern \cite[Corollary~2.14]{Rabern2007Double} gives the unrounded bound \(\chi\le(2D+\omega)/3\); see also \cite[Lemma~2.1]{Rabern2007Half}. The latter paper obtains \(\chi\le 3\Delta/4+\omega/4+1\) for at least one of a graph and its complement. The Borodin--Kostochka result \cite[Theorem~A]{Rabern2007EJC} and the results on disconnected complements \cite{Rabern2008Note} are distinct.

Murff and Arsiwalla \cite[Theorem~1.2 and Corollary~1.3]{MurffArsiwalla2026} obtain the quarter bound for all graphs. Section~\ref{subsec:limits} compares their individual-column bounds and their conditional one-third estimate on the same family.

\section{Minimum partial colorings}\label{sec:minstates}

Suppose \(G,k\) satisfy the hypotheses of Theorem~\ref{thm:weighted} but \(\chi(G)>k\). To make every vertex available as an omission, we pass to an induced subgraph \(F\) of minimum order with \(\chi(F)>k\). Then \(F-x\) is \(k\)-colorable for every \(x\in V(F)\), so \(\chi(F)=k+1\).

A \emph{state} consists of an omitted vertex \(x\), the \emph{omission}, and a proper \(k\)-coloring of \(F-x\). All \(k\) colors occur on \(N_F(x)\), since a missing color would extend the coloring to \(x\).

We group the colors into \(t=\lfloor k/2\rfloor\) pairs \(C_1,\dots,C_t\) with one color left over for odd \(k\). Each pair has one \emph{reserved} color and one \emph{ordinary} color. Let \(D_j\) consist of the vertices colored from \(C_j\). Pair \(j\) is \emph{tight} if \(x\) has exactly two neighbors in \(D_j\), necessarily one of each color. Each nontight pair accounts for at least one of the \(d_F(x)-k\) repetitions. Thus the number of tight pairs is at least
\begin{equation}\label{eq:tight-count}
  t - (d_F(x) - k)
  = \lfloor 3k/2 \rfloor - d_F(x)
  \ge \lfloor 3k/2 \rfloor - d_G(x)
  = w(x).
\end{equation}

We want to move the omission through a tight pair without losing tightness of that pair. Among all states, varying both the omission and the coloring, we minimize lexicographically
\begin{equation}\label{eq:potential}
  \Biggl(\#\{\text{vertices with a reserved color}\},\; \sum_{j=1}^{t} |E(F[D_j])|\Biggr).
\end{equation}
Because \(F\) is finite, a minimum state exists. In a given state, a \emph{cell} is a connected component of \(F[D_j]\) (for some \(1 \le j \le t\)) on which the reserved and ordinary colors of \(C_j\) occur equally often. Interchanging the two colors of \(C_j\) on any collection of cells yields a proper coloring of \(F - x\) that preserves both coordinates of \eqref{eq:potential}.

\begin{lemma}[Exchange]\label{lem:exchange}
In a minimum state omitting \(x\), let pair \(j\) be tight and let \(W\) be the vertex set of the connected component containing \(x\) in \(F[J]\), where \(J = D_j \cup \{x\}\). Then \(F[W]\) is an induced odd cycle (possibly a triangle). For every \(a \in W\), one can move the omission from \(x\) to \(a\) while maintaining a minimum state and leaving all colors outside \(W\) unchanged. In the resulting state, the cell \(W \setminus \{x\}\) becomes \(W \setminus \{a\}\), and every other component of every color pair remains unchanged.
\end{lemma}

\begin{proof}
It suffices to see what happens one edge at a time. Let \(z \in D_j\) be a neighbor of \(x\) in \(F\). Moving the omission to \(z\) means giving \(x\) the color of \(z\) and uncoloring \(z\). Since \(j\) is tight, no other neighbor of \(x\) has that color, so we obtain a proper coloring of \(F - z\). The first coordinate of \eqref{eq:potential} is unchanged. The vertices colored from \(C_j\) now form \(J \setminus \{z\}\), so the second coordinate changes by
\[
  |E(F[J \setminus \{z\}])| - |E(F[J \setminus \{x\}])| = 2 - d_{F[J]}(z).
\]
The new omission \(z\) must see both colors of \(C_j\), so \(d_{F[J]}(z) \ge 2\). Minimality of \eqref{eq:potential} gives the reverse inequality \(2 - d_{F[J]}(z) \ge 0\), hence \(d_{F[J]}(z) = 2\). The state is again minimum, pair \(j\) is tight at \(z\), and adjoining \(z\) to the new \(D_j\) recovers \(J\).

Repeating along paths in \(F[W]\) reaches every \(a\in W\) as a minimum-state omission, always with \(d_{F[J]}(a)=2\) and with colors fixed outside \(W\). Thus \(F[W]\) is connected and 2-regular, hence a cycle. If it were even, alternating the colors of \(C_j\) around it would color all of \(F\), since no edge joins \(W\) to \(J\setminus W\). So the cycle is induced and odd. Deleting any \(a\in W\) leaves a path of even order with equally many vertices of each color, hence a cell. All other components are unchanged.
\end{proof}

In a minimum state omitting \(x\), the cell \(W \setminus \{x\}\) of Lemma~\ref{lem:exchange} is the \emph{target} of the tight pair \(j\). The second coordinate forced the cycle; the first will let us compare different pairs.

\begin{lemma}[Transfer]\label{lem:transfer}
In a minimum state, suppose \(y\) belongs to a cell in \(D_i\), and let \(j \ne i\) be another pair. If every neighbor of \(y\) in \(D_j\) belongs to a cell of \(D_j\), then some single cell of \(D_j\) contains neighbors of \(y\) of both colors of \(C_j\).
\end{lemma}

\begin{proof}
If no cell of \(D_j\) contains neighbors of \(y\) of both colors of \(C_j\), we can free the ordinary color. Indeed, on each cell of \(D_j\) we can interchange the colors of \(C_j\) independently so that no neighbor of \(y\) there has the ordinary color of \(C_j\). All neighbors of \(y\) in \(D_j\) lie in cells by hypothesis, so \(y\) now sees no vertex of the ordinary color of \(C_j\). On the cell of \(D_i\) containing \(y\) we can likewise arrange that \(y\) has the reserved color of \(C_i\). These interchanges preserve properness and both coordinates of \eqref{eq:potential}. Recoloring \(y\) with the ordinary color of \(C_j\) now gives a proper coloring of \(F - x\) and decreases the first coordinate of \eqref{eq:potential} by \(1\), a contradiction.
\end{proof}

\section{The recording tree and projections}\label{sec:tree}

An exchange changes the occupants of a cell, but we want to recognize that cell in other states. In a minimum state \(\pi_r\) omitting a root vertex \(r \in V(F)\), each cell of \(\pi_r\) receives its initial vertex set as a permanent \emph{label}. The label stays with its color pair and passes to the path left by an exchange in Lemma~\ref{lem:exchange}. No other cell changes.

The tree \(T\) alternates between \emph{vertex nodes} and \emph{label nodes}. Each vertex node \(y\) stores a minimum state \(\pi_y\) omitting \(y\). Initially only the root \(r\) and its state \(\pi_r\) are present. As long as some stored state \(\pi_b\) has a target with an unselected label \(A\), we select \(A\) once and for all. The new label node \(A\) has parent \(b\), and we write
\[
  b_A = b, \qquad W_A = \{b\} \cup A.
\]
Each \(a \in A\) becomes a child of \(A\). For each \(a \in A\), the state stored at \(a\) is the minimum state \(\pi_a\) of Lemma~\ref{lem:exchange} obtained by moving the omission from \(b\) to \(a\) along the cycle on \(W_A\). We start from the same \(\pi_b\) for each child \(a\) and store none of the intermediate states along the cycle.

An unselected label retains its initial occupants in every stored state, because each exchange modifies only its own target cell. Hence when a label \(A\) is selected, its members are disjoint from all previously created vertex nodes, so every member \(a \in A\) enters the tree as a new vertex node. Because there are only finitely many initial cells in \(\pi_r\), the construction terminates. Let \(\mathcal{A}\) be the set of selected labels and \(R \subseteq V(F)\) the set of vertex nodes at termination. Then
\begin{equation}\label{eq:R-partition}
  R = \{r\} \sqcup \bigsqcup_{A \in \mathcal{A}} A,
\end{equation}
and for each \(A \in \mathcal{A}\) the induced subgraph \(F[W_A]\) is an odd cycle. Define
\[
  L_A = \{y \in R : A \text{ is a target in } \pi_y\}.
\]
\newpage
By construction and Lemma~\ref{lem:exchange}, \(W_A \subseteq L_A\). Every stored state \(\pi_y\) is minimum, and by termination every target of \(\pi_y\) belongs to \(\mathcal{A}\). Hence \eqref{eq:tight-count} implies that every \(y \in R\) belongs to at least \(w(y)\) sets \(L_A\).

For \(y \in R\) and \(A \in \mathcal{A}\), the occupants \(A[y]\) of the cell labeled \(A\) in \(\pi_y\) are determined by a single missing vertex. The projection \(p_A(y) \in W_A\) is the child \(a \in A\) of \(A\) on the path from \(r\) to \(y\) if this path passes through \(A\), and \(p_A(y) = b_A\) otherwise. For every \(y \in R\) we have
\begin{equation}\label{eq:cell-occupants}
  A[y] = W_A \setminus \{p_A(y)\}, \qquad
  p_A(a) = a \ \ (a \in W_A), \qquad
  R \setminus \{y\} = \bigsqcup_{A \in \mathcal{A}} A[y].
\end{equation}
Indeed, along the tree path from \(r\) to \(y\), each label node is traversed at most once. Stepping from \(b_A\) through \(A\) to \(a \in A\) removes \(a\) and inserts \(b_A\) in cell \(A\) while leaving all other cells unchanged, so induction down the path from \(R \setminus \{r\} = \bigsqcup_{A \in \mathcal{A}} A\) yields \eqref{eq:cell-occupants}. Unselected cells, noncell components, and the leftover color class remain fixed across all stored states.

The point of retaining \(p_A\) is that for every \(A \in \mathcal{A}\) and child \(a \in A\),
\begin{equation}\label{eq:subtree-contain}
  \{y \in L_A : p_A(y) = a\}
  \subseteq \{\text{vertex nodes in the subtree of } T \text{ rooted at } a\},
\end{equation}
where the subtree rooted at \(a\) includes \(a\) itself.

\section{Cliques across different states}\label{sec:cliques}

To apply the clique bound we need to compare omissions in different states. For a selected label \(A \in \mathcal{A}\) of pair \(j\), write \(W = W_A\), \(L = L_A\), and \(p = p_A\). Two vertices \emph{meet} if they coincide or are adjacent in \(F\). We write \(N[y] = \{y\} \cup N_F(y)\) for the closed neighborhood of \(y\) in \(F\).

\begin{lemma}[Two neighbors in a specified cell]\label{lem:two-neighbors}
For every \(y \in L \setminus W\) and every \(z \in R \setminus \{y\}\), the vertex \(y\) has at least two neighbors in \(A[z]\). Moreover, if \(z \in L\), then \(y\) also has at least two neighbors in the occupants of \(A\) after any single application of Lemma~\ref{lem:exchange} from \(\pi_z\) into its target \(A\).
\end{lemma}

\begin{proof}
Because \(y \in L\), pair \(j\) is tight in \(\pi_y\) with target \(A[y]\), so the two neighbors of \(y\) in pair \(j\) in \(\pi_y\) both lie in \(A[y]\). By \eqref{eq:cell-occupants}, passing from \(\pi_y\) to \(\pi_z\) replaces at most one vertex in each selected cell and changes nothing outside the selected cells. In particular, at least one neighbor of \(y\) from \(A[y]\) still lies in \(A[z]\).

In \(\pi_z\), the vertex \(y\) is not omitted, so by \eqref{eq:cell-occupants} it belongs to some selected cell of some pair \(i\). We must have \(i \ne j\): if \(i = j\), then the surviving edge from \(y\) to \(A[z]\) would force \(y\) into the connected component \(A[z] \subseteq W\), contradicting \(y \notin W\).

The surviving edge alone does not give two neighbors of \(y\) in a single cell of pair \(j\) in \(\pi_z\). But no unchanged component of pair \(j\) (noncell or unselected cell) contains a neighbor of \(y\), since \(y\) had none there in \(\pi_y\). For any selected cell \(B \ne A\) in pair \(j\), no neighbor of \(y\) belonged to \(B[y]\). At most one vertex is new in \(B[z]\), so \(B[z]\) contains at most one neighbor of \(y\). Thus all neighbors of \(y\) in pair \(j\) in \(\pi_z\) lie in cells, and only \(A[z]\) can contain two. By Lemma~\ref{lem:transfer} some cell of pair \(j\) contains neighbors of \(y\) of both colors of \(C_j\). It must be \(A[z]\).

If \(z \in L\), then \(A\) is a target in \(\pi_z\). Applying Lemma~\ref{lem:exchange} from \(\pi_z\) into \(A\) preserves minimality of the state, leaves the cell of pair \(i\) containing \(y\) untouched (since \(i \ne j\)), and leaves every component of pair \(j\) other than \(A\) untouched. Thus every neighbor of \(y\) in pair \(j\) still belongs to a cell, and every cell other than the updated cell \(A\) still contains at most one neighbor of \(y\). Applying Lemma~\ref{lem:transfer} to this (possibly unrecorded) minimum state yields the second assertion.
\end{proof}

\begin{lemma}[Comparison]\label{lem:comparison}
For every \(y \in L\),
\begin{equation}\label{eq:trace}
  N[y] \cap W = N[p(y)] \cap W.
\end{equation}
Furthermore, for any \(x, y \in L\), if \(p(x)\) and \(p(y)\) meet, then \(x\) and \(y\) meet.
\end{lemma}

\begin{proof}
If \(y \in W\), then \(p(y) = y\) by \eqref{eq:cell-occupants}, giving \eqref{eq:trace}. For \(y \in L \setminus W\), put \(a = p(y) \in W\) and \(U = W \setminus \{a\} = A[y]\). Both \(F[U \cup \{a\}] = F[W]\) and \(F[U \cup \{y\}]\) are induced cycles, the latter by tightness of pair \(j\) at \(y\) and Lemma~\ref{lem:exchange}. For each \(u \in U\), both cycles give \(u\) degree \(2\) and agree on all edges within \(U\). Thus \(u\) is adjacent to \(y\) if and only if \(u\) is adjacent to \(a\).

The two cycles alone do not tell us whether \(y\) is adjacent to \(a\). For this we need a state omitting one of the two neighbors \(u \in U\) of \(y\). In \(\pi_u\), the cell \(A[u] = (U \setminus \{u\}) \cup \{a\}\) loses the neighbor \(u\) of \(y\) and gains \(a\). Only one original neighbor of \(y\) in \(U\) remains. By Lemma~\ref{lem:two-neighbors}, \(y\) has at least two neighbors in \(A[u]\), forcing \(y\) to be adjacent to \(a\). This proves \eqref{eq:trace}.

The second assertion is immediate if \(x = y\), and if one of \(x, y\) lies in \(W\) it follows from \eqref{eq:trace}. Suppose \(x, y \in L \setminus W\) are distinct and \(p(x)\) meets \(p(y)\). Since \(F[W]\) is an induced cycle, \(|N[p(y)] \cap W| = 3\), so by \eqref{eq:trace} exactly three neighbors of \(y\) lie in \(W\), including \(p(x)\). Thus \(A[x] = W \setminus \{p(x)\}\) contains exactly two neighbors of \(y\). Here we need one further exchange, possibly outside the tree. From \(\pi_x\), Lemma~\ref{lem:exchange} lets us move the omission from \(x\) to one of those two neighbors in \(A[x]\). The cell \(A\) loses that neighbor and gains \(x\). By the second assertion of Lemma~\ref{lem:two-neighbors}, \(y\) still has at least two neighbors in \(A\), so \(y\) must see \(x\).
\end{proof}

In particular, when \(W_A\) is a triangle, every two vertices in \(W_A\) meet, so \(L_A\) is a clique in \(F\) (and hence in \(G\)). For any longer odd cycle \(F[W_A]\), partitioning \(L_A\) into classes by the value of \(p_A\) yields a cyclic sequence of classes in which each individual class and the union of any two cyclically consecutive classes are cliques in \(F\) (and hence in \(G\)). No constraint on edges between nonconsecutive classes is needed.

\section{The aggregated truncated-subtree inequality}\label{sec:branch}

The coloring has given us two facts: consecutive classes form cliques, and each child class lies in its own branch. We isolate the count on a finite alternating tree \(T\) as in Section~\ref{sec:tree}. The root \(r\) is a vertex node. A label \(A\in\mathcal A\) has a vertex parent \(a_0\) and \(2m_A\) vertex children \(a_1,\dots,a_{2m_A}\), where \(m_A\ge 1\). Write \(\mathcal C(v)\) for the label children of \(v\in R\). For each \(A\), the set \(L_A\subseteq R\) is partitioned into classes \(B_0,\ldots,B_{2m_A}\) in cyclic order, with
\[
  B_i \subseteq \{\text{vertex nodes in the subtree of } T \text{ rooted at } a_i\}
  \qquad \text{for } 1 \le i \le 2m_A.
\]
No subtree containment is required for the parent class \(B_0\).

\begin{lemma}[Total excess]\label{lem:excess}
Let \(q : R \to [0,\infty)\) be nonnegative weights on the vertex nodes. Assume that for each \(A \in \mathcal{A}\):
\begin{itemize}
  \item if \(m_A = 1\), then \(q(L_A) \le 2\);
  \item if \(m_A \ge 2\), then \(q(B_i) + q(B_{i+1}) \le 2\) for every \(i \in \mathbb{Z}/(2m_A+1)\mathbb{Z}\).
\end{itemize}
Then
\begin{equation}\label{eq:total-excess}
  3 \sum_{A \in \mathcal{A}} \bigl(q(L_A) - 2m_A\bigr)_+
  \le q(R) - \min\{1, q(R)\},
\end{equation}
where \(u_+ = \max\{u, 0\}\).
\end{lemma}

\begin{proof}
Subtrees belonging to different labels may be nested. Rather than sum their masses, we compare the truncated mass at each node with the sum of the truncated masses at its children. For a node \(u\) of \(T\), let \(M(u)\) be the total \(q\)-weight of the vertex nodes in the subtree rooted at \(u\), including \(u\) itself if \(u \in R\). We use \(f(s) = \min\{1, s\}\) for \(s \ge 0\). Indeed, \(f\) is subadditive: given \(s_1,\dots,s_\ell \ge 0\), if some \(s_i \ge 1\) then \(\sum_i f(s_i) \ge 1 \ge f(\sum_i s_i)\), and otherwise \(\sum_i f(s_i) = \sum_i s_i \ge f(\sum_i s_i)\).

At a label \(A \in \mathcal{A}\) with \(m = m_A\) and children \(a_1,\dots,a_{2m}\), write \(M_i = M(a_i)\) for \(1 \le i \le 2m\), \(b_i = q(B_i)\) for \(0 \le i \le 2m\), and \(e = \bigl(\sum_{i=0}^{2m} b_i - 2m\bigr)_+\). Since \(M(A) = \sum_{i=1}^{2m} M_i\), the gain from truncating the child masses separately is nonnegative. We claim that it covers three times the excess:
\begin{equation}\label{eq:label-step}
  3e + f\bigl(M(A)\bigr) \le \sum_{i=1}^{2m} f(M_i).
\end{equation}
If \(e=0\), as for triangles, this is just subadditivity. Suppose \(e>0\), so \(m\ge2\). Deleting any index \(i\) leaves a path covered by \(m\) disjoint consecutive pairs of total weight at most \(2m\). Hence \(b_i\ge e\) for every class, including the parent class. The same lower bound on a neighboring class gives \(b_i\le 2-e\), whence \(0<e\le1\). On either side of the truncation point these bounds give \(2\min\{1,b_i\}\ge b_i+e\). Since \(M_i\ge b_i\) for each child, summing over the children and using the upper bound on the parent class yields
\[
\begin{aligned}
  \sum_{i=1}^{2m} f(M_i)
   &\ge \tfrac12(2m+e-b_0+2me) \\[-1pt]
   &\ge m-1+(m+1)e = 1+(2m-1)e+(m-2)(1-e) \\
   &\ge 1+(2m-1)e \ge 1+3e.
\end{aligned}
\]
Since \(f(M(A))\le 1\), the first unit suffices for the label itself, proving \eqref{eq:label-step}. The coefficient left for the excess increases with the cycle length. Its minimum over cycles with positive excess is \(2m-1=3\), attained for a pentagon.

At every vertex node \(v \in R\), we have \(M(v) = q(v) + \sum_{A \in \mathcal{C}(v)} M(A)\), so subadditivity of \(f\) and \(f(q(v)) \le q(v)\) yield
\begin{equation}\label{eq:vertex-step}
  f\bigl(M(v)\bigr) \le q(v) + \sum_{A \in \mathcal{C}(v)} f\bigl(M(A)\bigr).
\end{equation}
In the sum of \eqref{eq:label-step} over \(A \in \mathcal{A}\) and \eqref{eq:vertex-step} over \(v \in R\), every nonroot node \(u\) is a child exactly once. Its contribution \(f(M(u))\) therefore cancels, leaving only the truncation at the root:
\[
  f\bigl(M(r)\bigr) + 3 \sum_{A \in \mathcal{A}} \bigl(q(L_A) - 2m_A\bigr)_+ \le \sum_{v \in R} q(v) = q(R).
\]
Since \(M(r) = q(R)\), this is \eqref{eq:total-excess}.
\end{proof}

\begin{remark}[Sharpness of the constant \(3\) in Lemma~\ref{lem:excess}]\label{rem:sharp}
Equality in the bound with coefficient \(3\) in \eqref{eq:label-step} already occurs for \(m = 2\) with five singleton classes of weight \(1\) and \(M_1 = M_2 = M_3 = M_4 = 1\). Then \(e = 1\) and both sides of \eqref{eq:label-step} equal \(4\), though one unit of slack remains in \eqref{eq:total-excess}.

Even in \eqref{eq:total-excess} the coefficient \(3\) cannot be increased under the hypotheses of Lemma~\ref{lem:excess}. The reason is that an entire chain can reuse the same two endpoint weights. For any \(t \ge 1\) the chain has \(t\) labels \(A_1,\dots,A_t\), each with \(m = 2\). The root \(r = v_0\) has weight \(1\). For \(j \in \{1,\dots,t\}\), the label \(A_j\) has parent \(v_{j-1}\), three leaf children \(x_j, y_j, z_j\) of weight \(1\) and a fourth child \(v_j\) of weight \(0\) if \(j < t\) and weight \(1\) if \(j = t\). The classes of \(A_j\) are \(\{v_{j-1}, r\}\), \(\{x_j\}\), \(\{y_j\}\), \(\{z_j\}\) and \(\{v_j, v_t\}\), with coincident endpoints counted only once. Each class has weight \(1\), and each child class lies in the required subtree. Thus \(\sum_{j=1}^t e_{A_j} = t\) while \(q(R) = 3t + 2\), so \((q(R) - 1)/\sum_j e_{A_j} = 3 + 1/t \to 3\). This is an example for the abstract inequality; we do not assert that a graph realizes the chain as an exchange tree.
\end{remark}

\section{Proof of Theorem~\ref{thm:weighted} and structural limits}\label{sec:closing}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
The comparison cliques in the minimal counterexample \(F\) of Sections~\ref{sec:minstates} through~\ref{sec:cliques} allow us to apply the tree inequality. On its recording tree \(T\), with vertex nodes \(R\) and labels \(\mathcal{A}\), we give the vertices in \(R\) the weights
\[
  q(y) = \frac{1}{w(y) - 1/3} > 0 \qquad (y \in R).
\]
For \(A \in \mathcal{A}\) we have \(2m_A = |A| = |W_A| - 1\). In cyclic order on \(F[W_A]\), the parent \(a_0 = b_A\) is followed by the children \(a_1,\dots,a_{2m_A} \in A\). The classes of \(L_A\) are \(B_i = \{y \in L_A : p_A(y) = a_i\}\) for \(0 \le i \le 2m_A\). For \(1 \le i \le 2m_A\) the required containment is \eqref{eq:subtree-contain}. Lemma~\ref{lem:comparison} makes \(L_A\) a clique in \(G\) if \(m_A = 1\), and \(B_i \cup B_{i+1}\) a clique in \(G\) for each cyclic index \(i\) if \(m_A \ge 2\). Thus \eqref{eq:clique-test} gives precisely the weight bounds in Lemma~\ref{lem:excess}.

The coefficient in the tree inequality explains the subtraction in the denominator. Each row must contribute one unit for its vertex and a further third of its weight to offset the possible excess in the columns. Both contributions appear in the incidence sum
\[
  I = \sum_{A \in \mathcal{A}} q(L_A) = \sum_{y \in R} q(y)\, \#\{A \in \mathcal{A} : y \in L_A\}.
\]
For each \(y \in R\), the termination condition and \eqref{eq:tight-count} give \(\#\{A \in \mathcal{A} : y \in L_A\} \ge w(y)\). Since \(q(y)w(y) = 1 + \frac{1}{3}q(y)\), summing over \(y \in R\) gives
\[
  I \ge \sum_{y \in R} q(y)w(y) = |R| + \frac{1}{3} q(R).
\]
For the columns, \eqref{eq:R-partition} gives \(\sum_{A \in \mathcal{A}} 2m_A = \sum_{A \in \mathcal{A}} |A| = |R| - 1\). The excess above this total is at most the sum of the positive excesses, so Lemma~\ref{lem:excess} gives
\[
  I = \sum_{A \in \mathcal{A}} q(L_A)
  \le \sum_{A \in \mathcal{A}} 2m_A + \sum_{A \in \mathcal{A}} \bigl(q(L_A) - 2m_A\bigr)_+
  \le |R| - 1 + \frac{1}{3}\bigl(q(R) - \min\{1, q(R)\}\bigr).
\]
The terms involving one third of the total weight cancel. Even if we discarded the truncated mass at the root, the columns would still fall short by one, since the root is never introduced by a column. Keeping the root term gives
\[
  1 + \frac{1}{3}\min\{1, q(R)\} \le 0,
\]
a contradiction since \(q(R) > 0\). Hence \(\chi(G) \le k\).
\end{proof}

\subsection{What the clique test detects on a blown-up pentagon}\label{subsec:limits}

The pentagon that determines the coefficient in the tree inequality also separates the coloring bounds. In \(H_m=C_5[K_m]\), where \(m\ge1\), the bags \(V_0,\ldots,V_4\) are cliques of order \(m\). Consecutive bags modulo five are completely joined and all other pairs of bags are anticomplete. We have
\[
 D=3m,\qquad \omega=2m,\qquad \alpha=2,\qquad \chi(H_m)=\lceil 5m/2\rceil.
\]
Indeed, an independent set meets at most two bags, with at most one vertex in each. Thus a color class has size at most two. For \(m=2a\), matching the first half of \(V_i\) with the second half of \(V_{i+2}\) for each \(i\) gives \(5a\) disjoint independent pairs covering all vertices. For \(m=2a+1\), the same matching on \(2a\) vertices per bag leaves a pentagon, which we color with three fresh colors. Both colorings attain the lower bound.

The bags show exactly what a separate column count loses. With one representative per bag in \(W\) and \(L=V(H_m)\), we obtain the admissible pair of Murff and Arsiwalla \cite[Example~5.5]{MurffArsiwalla2026}, who also give the coloring for \(m=6\). The classes are the bags, so consecutive classes together form a maximum clique. Their parameter \(\sigma\) is the largest order of a clique \(K\) for which some \(z\notin K\) satisfies \(|K|/2\le |N(z)\cap K|<|K|\), or zero if none exists. The choice \(K=V_i\cup V_{i+1}\) and \(z\in V_{i+2}\) gives \(\sigma=2m\). Thus \(2|L|=5\sigma\) and \(3|L|=5D\). The column contains five bags and a maximum clique only two. Dividing the column size by the four child positions therefore costs more than half the clique number: \(|L|/(4\omega)=5/8\). This concerns one admissible column, not its realization in a recording tree.

For \(m=12t\), \(t\ge1\), we have \(D=36t\) and \(\omega=\sigma=24t\). The bound \(\lceil 2(\Delta+\lceil\omega/2\rceil)/3\rceil\) of \cite[Corollary~5.7]{MurffArsiwalla2026} requires \(5D\le6\omega\) or \(5\sigma\le4\omega\); here \(180t>144t\) and \(120t>96t\). The local quarter and pair bounds of \cite[Theorem~1.2 and Corollary~5.6]{MurffArsiwalla2026} maximize, respectively, \(\lceil 3(d(v)+\lceil\omega(v)/3\rceil)/4\rceil\) and \(\lceil 2(d(v)+\lceil5\omega(v)/8\rceil)/3\rceil\). Substituting \(d(v)=36t-1\) and \(\omega(v)=24t\) gives
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
  \chi(H_{12t})=\lceil(D+\omega)/2\rceil & \text{Corollary~\ref{cor:local-global}} & \text{quarter} & \text{pairs} \\[3pt]
  30t & 32t & 33t & 34t .
\end{array}
\]

The row estimate can also be tight in isolation. In a local multiplicity pattern, suppose \(b\) colors occur twice around the omission, in distinct pairs, and all others once. For any \(0\le b\le\lfloor k/2\rfloor\) the degree is \(k+b\) and exactly \(\lfloor k/2\rfloor-b\) pairs are tight. This attains \eqref{eq:tight-count} at the level of multiplicities, not necessarily together with the preceding column.

The sufficient criterion itself can be tested directly. On \(H_{12t}\) at the optimum \(k=5m/2\), every vertex has \(w(v)=3m/4+1<m\). Hence a clique \(Q\) of order \(2m\) satisfies
\[
  \sum_{v\in Q}\frac{1}{w(v)-1/3} > \sum_{v\in Q}\frac{1}{w(v)} = \frac{2m}{3m/4+1}>2.
\]
Even dropping the additive correction would not make the present degree-based clique test certify the optimum. This does not rule out a sharper exchange argument.

\section{One-shot coloring on \texorpdfstring{\(C_5[K_m]\)}{C5[Km]}}\label{sec:obstruction}

The one-third palette \(k=\lceil 8m/3\rceil\) suffices for these graphs. A different question is whether a single round of random proposals typically leaves a partial coloring that passes the greedy test, even if the retention rule sees all proposals at once. For \(\lceil 5m/2\rceil\le k\le 3m\) the model is as follows.
\begin{enumerate}
  \item Each vertex independently proposes a uniformly random color from \(\{1,\dots,k\}\).
  \item A retention rule keeps any subset of proposals forming a proper partial coloring of \(H_m\). It may inspect all proposals jointly and use auxiliary randomness. This includes simultaneous conflict erasure, priority rules and arbitrary deactivation.
  \item The greedy-completion test requires that \emph{every uncolored vertex have strictly more available colors than uncolored neighbors}. This suffices for completion in any order: coloring a neighbor costs at most one available color and removes one uncolored neighbor.
\end{enumerate}

In units of the bag size, the palette size is \(s = k/m \in [5/2, 3]\) and the saving over the greedy bound is \(x = 3 - s \in [0, 1/2]\). A given color is absent from a given bag with probability \(u_m = (1 - 1/k)^m\). We shall compare the saving with the mean supply of repeated colors per bag on the same scale. For this purpose we put
\[
  P(u) = 1 - 5u^3 + 5u^4 - u^5, \qquad
  \rho_m = \frac{s}{5} P(u_m), \qquad
  \rho(x) = \frac{3 - x}{5} P\bigl(e^{-1/(3-x)}\bigr).
\]

\begin{theorem}[Finite bounds and asymptotic cutoff for one-shot coloring on \(H_m\)]\label{thm:oneshot}
Let \(m \ge 12\) and let \(k\) be an integer with \(5m/2 \le k \le 3m\).
\begin{enumerate}
  \item[(a)] If \(x > \rho_m\), then under every retention rule the probability of passing the greedy-completion test is at most
  \begin{equation}\label{eq:obst-upper}
    5\exp(-m/512) + \exp\bigl(-5(x - \rho_m)^2 m / 8\bigr).
  \end{equation}
  Outside an event of at most this probability, at least \(m/16\) vertices fail the test.
  \item[(b)] If \(x < \rho_m\), there exists a retention rule whose probability of failing the greedy-completion test is at most
  \begin{equation}\label{eq:obst-lower}
    5\exp\bigl(-(\rho_m - x)^2 m / 46\bigr).
  \end{equation}
  \item[(c)] There is a unique root \(x_* \in [0, 1/2]\) of \(x_* = \rho(x_*)\), and it satisfies
  \[
    \frac{177601}{10^6} < x_* < \frac{177602}{10^6}.
  \]
  Consequently, for fixed \(\varepsilon \in [0, 1/2]\) and \(k = \lceil (3 - \varepsilon)m \rceil\), the success probability tends to \(0\) exponentially in \(m\) when \(\varepsilon > x_*\), whereas some retention rule succeeds with probability tending to \(1\) exponentially when \(\varepsilon < x_*\).
\end{enumerate}
\end{theorem}

\subsection{Available nonconsecutive pairs}\label{subsec:pairs}

For an uncolored vertex \(v \in V_i\) after retention, only repeated colors among its neighbors help. Indeed, if \(c_v\) counts the colored neighbors of \(v\) and \(d'_v\) their distinct colors, then the greedy condition \(k - d'_v > (3m - 1) - c_v\) is equivalent to \(c_v - d'_v \ge 3m - k = xm\). Since \(V_{i-1} \cup V_i\) and \(V_i \cup V_{i+1}\) are cliques, a repeated color in \(N(v)\) must occur once in \(V_{i-1}\) and once in \(V_{i+1}\). Writing \(R_i\) for the number of colors retained in both \(V_{i-1}\) and \(V_{i+1}\), we have \(c_v - d'_v = R_i\) for every uncolored \(v \in V_i\).

The supply of repetitions is shared among the five bags. Let \(Y\) count the colors proposed in at least two nonconsecutive bags of \(H_m\). A retained pair of one color determines a unique common neighboring bag \(V_i\) on the \(5\)-cycle. Since \(\alpha(H_m) = 2\), no color supplies a second pair. Thus every rule satisfies
\begin{equation}\label{eq:Ri-sum}
  \sum_{i=0}^{4} R_i \le Y.
\end{equation}
For a single color \(c\), the five indicators of \(c\) being absent from \(V_0,\dots,V_4\) are independent Bernoulli random variables of mean \(u_m = (1 - 1/k)^m\). The set of bags where \(c\) is proposed fails to contain a nonconsecutive pair if and only if it is empty (\(1\) subset), a singleton (\(5\) subsets), or an adjacent pair (\(5\) subsets). Therefore the probability that \(c\) contributes to \(Y\) is
\[
  1 - u_m^5 - 5(1 - u_m)u_m^4 - 5(1 - u_m)^2 u_m^3 = 1 - 5u_m^3 + 5u_m^4 - u_m^5 = P(u_m),
\]
and linearity of expectation gives \(\E[Y] = kP(u_m) = 5m\rho_m\), regardless of dependence among colors.

Equality in \eqref{eq:Ri-sum} is possible because different colors never compete for a vertex. Each \(c \in \{1,\dots,k\}\) receives a uniform random permutation of the five centers \(\{0,1,2,3,4\}\), independent of the proposals and of the other permutations. If \(c\) does not contribute to \(Y\), we discard every proposal of \(c\). Otherwise the first center \(i\) in the permutation for which \(c\) occurs in both \(V_{i-1}\) and \(V_{i+1}\) determines the pair. In a fixed vertex order we retain the first proposer of \(c\) in \(V_{i-1}\) and the first proposer of \(c\) in \(V_{i+1}\), discarding all other proposals of \(c\). By rotational symmetry of the center choices, \(\E[R_i] = \frac{1}{5}\E[Y] = m\rho_m\) for every \(i\).

\subsection{Concentration with explicit constants}\label{subsec:conc}

The upper bound on success needs concentration of the total supply, whereas the lower bound needs concentration in each bag. For both we use the following bounded-differences estimate. Suppose \(Z\) depends on independent finite-valued variables \(X_1,\dots,X_N\), changing \(X_j\) alters \(Z\) by at most \(c_j\), and \(S = \sum_{j=1}^N c_j^2 > 0\). Then for every \(a > 0\),
\begin{equation}\label{eq:mcdiarmid}
  \Prob(Z - \E[Z] \ge a) \le \exp\bigl(-a^2/(2S)\bigr),
  \qquad
  \Prob(Z - \E[Z] \le -a) \le \exp\bigl(-a^2/(2S)\bigr).
\end{equation}
Exposing \(X_1,\dots,X_N\) in order gives the martingale differences \(B_j = \E[Z \mid X_1,\dots,X_j] - \E[Z \mid X_1,\dots,X_{j-1}]\). Independence lets us use the same realization of \((X_{j+1},\dots,X_N)\) when comparing two values of \(X_j\). Thus \(|B_j| \le c_j\) and \(\E[B_j \mid X_1,\dots,X_{j-1}] = 0\). For \(c_j > 0\) and \(\lambda \in \mathbb{R}\), convexity of \(g(t) = e^{\lambda t}\) on \([-c_j, c_j]\) bounds \(e^{\lambda B_j}\) by the chord joining the values at \(\pm c_j\). Taking conditional expectations gives the bound \(\cosh(\lambda c_j) \le \exp(\lambda^2 c_j^2 / 2)\) since \((2r)! \ge 2^r r!\) for all \(r \ge 0\). The bound holds also when \(c_j = 0\). Iteration gives \(\E[\exp(\lambda(Z - \E[Z]))] \le \exp(\lambda^2 S / 2)\), and Markov's inequality with \(\lambda = a/S\) (applied to \(-Z\) for the lower tail) proves \eqref{eq:mcdiarmid}.

A shortage of repetitions in a bag matters only if some vertex there is uncolored. To rule out a fully retained bag, let \(U_i\) count the distinct colors proposed in \(V_i\). For each nonnegative integer \(t\) we have \(\ind_{t>0} \le t - \binom{t}{2} + \binom{t}{3}\), since for \(t \ge 1\) the difference is \(\binom{t-1}{3} \ge 0\). Applying this to the multiplicity of each proposal color in \(V_i\) and taking expectations, we obtain from \(5m/2 \le k \le 3m\) and \(m \ge 12\) that
\[
  \frac{\E[U_i]}{m}
  = \frac{k}{m}(1 - u_m)
  \le 1 - \frac{m-1}{2k} + \frac{(m-1)(m-2)}{6k^2}
  \le 1 - \frac{1}{6} + \frac{1}{6m} + \frac{2}{75}
  < \frac{7}{8}.
\]
Changing one vertex's proposal in \(V_i\) alters \(U_i\) by at most \(1\), so \eqref{eq:mcdiarmid} with \(S = m\) and \(a = m/16\) gives \(\Prob(U_i \ge 15m/16) \le \exp(-m/512)\). By a union bound, with probability at least \(1 - 5\exp(-m/512)\), every bag has \(U_i < 15m/16\); since a clique can retain at most one vertex per proposed color, every bag then has more than \(m/16\) uncolored vertices under every retention rule.

Changing a proposal affects the eligibility of at most two colors in \(Y\), so \eqref{eq:mcdiarmid} applies to \(Y\) with \(S = 5m \cdot 2^2 = 20m\). For \(x > \rho_m\) the choice \(a = 5m(x - \rho_m)\) gives \(\Prob(Y \ge 5mx) \le \exp(-5(x - \rho_m)^2 m / 8)\). Outside the two exceptional events, \eqref{eq:Ri-sum} gives \(\sum_{i=0}^4 R_i \le Y < 5mx\). Some bag \(V_i\) therefore has \(R_i < xm\). All its uncolored vertices fail the test, and there are more than \(m/16\) of them in \(V_i\), whatever the retention rule. This proves Theorem~\ref{thm:oneshot}(a).

For the coordinated rule attaining equality in \eqref{eq:Ri-sum}, changing one vertex's proposal affects at most two colors and hence changes \(R_i\) by at most \(2\), while changing one color's random permutation changes \(R_i\) by at most \(1\). Thus \(S \le 5m \cdot 2^2 + k \cdot 1^2 \le 23m\). When \(x < \rho_m\), applying the lower tail of \eqref{eq:mcdiarmid} with \(a = m(\rho_m - x)\) to each \(R_i\) and taking a union bound over \(i \in \{0,\dots,4\}\) yields \(\Prob(\min_i R_i \le xm) \le 5\exp(-(\rho_m - x)^2 m / 46)\), proving Theorem~\ref{thm:oneshot}(b).

\newpage
\subsection{The threshold \texorpdfstring{\(x_*\)}{x*} and the local lemma barrier}\label{subsec:root-lll}

To pass from the finite estimates to a cutoff we need the required number of repetitions to overtake the mean supply just once. For \(u \in [0, 1]\) the support interpretation gives \(0 \le P(u) \le 1\), and
\[
  P'(u) = -5u^2(1 - u)(3 - u).
\]
Since \(\frac{4}{27} - u^2(1 - u) = (u - \frac{2}{3})^2(u + \frac{1}{3}) \ge 0\) on \([0, 1]\), we have \(0 \le -P'(u) \le 5 \cdot \frac{4}{27} \cdot 3 = \frac{20}{9}\). Writing \(s = 3 - x \in [5/2, 3]\) and \(u = e^{-1/s} \in (0, 1)\), we differentiate \(\rho(x) = \frac{s}{5}P(e^{-1/s})\) to obtain
\[
  \rho'(x) = -\frac{P(u)}{5} - \frac{u P'(u)}{5s} \le \frac{20/9}{5 \cdot (5/2)} = \frac{8}{45}.
\]
Hence \(H(x) = x - \rho(x)\) satisfies \(H'(x) \ge 37/45 > 0\) on \([0, 1/2]\). For \(z = 1/s \in [1/3, 2/5]\), the alternating Taylor sums \(T_j(z) = \sum_{r=0}^j (-z)^r / r!\) have decreasing term magnitudes, so \(T_{11}(z) \le e^{-z} \le T_{12}(z)\). Since \(P\) is strictly decreasing on \([0, 1]\), substituting \(T_{12}\) at \(x_1 = 177601/10^6\) and \(T_{11}\) at \(x_2 = 177602/10^6\) yields the exact rational certificates (checked in \texttt{verify.py})
\[
  H(177601/10^6) < -4 \times 10^{-7}, \qquad H(177602/10^6) > 5 \times 10^{-7}.
\]
By continuity and strict monotonicity, \(H\) has a unique root \(x_* \in (177601/10^6, 177602/10^6)\).

It remains to control the finite-size error and the rounding of the palette. Since \(0 \le e^{-1/k} - (1 - 1/k) \le 1/(2k^2)\), factoring \(a^m - b^m\) for \(a, b \in [0, 1]\) gives \(|u_m - e^{-1/s}| \le m/(2k^2)\). The derivative bound now yields
\[
  |\rho_m - \rho(x)| \le \frac{s}{5} \cdot \frac{20}{9} \cdot \frac{m}{2k^2} \le \frac{8}{75m}.
\]
Rounding to \(k = \lceil (3 - \varepsilon)m \rceil\) gives \(|x - \varepsilon| < 1/m\). Thus for fixed \(\varepsilon \ne x_*\), the gap \(|x - \rho_m|\) stays bounded away from \(0\) for all sufficiently large \(m\). By continuity, the required density of repetitions then exceeds the mean supply above the root and falls short below it. The finite bounds give the asserted exponential rates, proving Theorem~\ref{thm:oneshot}.

A small probability of success alone would not exclude a local lemma certificate. What matters is that outside the exceptional event in part~(a), many vertices fail the test at once.

\begin{corollary}[Failure of the asymmetric LLL product certificate]\label{cor:lll}
Let \(m \ge 8192\) and \(1/4 \le x \le 1/2\) with \(k = (3 - x)m\) integral. For each vertex \(v \in V(H_m)\), let \(E_v\) be the bad event that \(v\) is uncolored and fails the greedy-completion test under a given retention rule, with probability \(p_v = \Prob(E_v)\). Then the standard asymmetric Lov\'asz local lemma product inequalities
\begin{equation}\label{eq:lll-prod}
  p_v \le a_v \prod_{u \in N_\Gamma(v)} (1 - a_u)
  \qquad \text{for all } v \in V(H_m)
\end{equation}
have no solution \(a_v \in [0, 1)\) on any dependency graph \(\Gamma\) in which each bag \(V_i\) induces a clique. In particular, \eqref{eq:lll-prod} fails for the usual radius-two proposal-scope dependency graph of simultaneous conflict erasure on \(H_m\).
\end{corollary}

\newpage
\begin{proof}
The product inequalities allow at most one expected failure per dependency clique. To see that the five bags require more, note that for \(m \ge 12\) and \(x \ge 1/4\),
\[
  x - \rho_m
  \ge H(x) - \frac{8}{75m}
  \ge \frac{37}{45}\left(\frac{1}{4} - \frac{177602}{10^6}\right) - \frac{8}{75 \cdot 12}
  > \frac{1}{20}.
\]
Hence the exceptional probability \eqref{eq:obst-upper} is at most \(5e^{-m/512} + e^{-m/640} \le 6e^{-m/640}\). Using \(e^z \ge 1 + z\) for \(z \ge 0\), when \(m \ge 8192\) this is at most \(6/(1 + 8192/640) = 10/23 < 1/2\). By Theorem~\ref{thm:oneshot}(a), the expected number of bad vertices satisfies
\[
  \sum_{v \in V(H_m)} p_v > \frac{1}{2} \cdot \frac{m}{16} = \frac{m}{32} > 5.
\]
On the other hand, if \(a_v \in [0, 1)\) satisfy \eqref{eq:lll-prod}, then on any clique \(Q\) of \(\Gamma\),
\[
  \sum_{v \in Q} p_v
  \le \sum_{v \in Q} a_v \prod_{u \in Q \setminus \{v\}} (1 - a_u)
  \le 1,
\]
because the middle sum is the probability that exactly one event occurs among independent Bernoulli trials with success probabilities \(\{a_v : v \in Q\}\). Summing over the five disjoint bags \(V_0,\dots,V_4\) yields \(\sum_{v \in V(H_m)} p_v \le 5\), a contradiction. Under simultaneous conflict erasure, whether a neighbor of \(v\) keeps its color depends on proposals within distance \(2\) of \(v\), and in \(H_m\) every bag \(V_i\) lies inside the radius-\(2\) ball of every vertex of \(V_i\) (in fact, \(H_m\) has diameter \(2\)).
\end{proof}

At the one-third palette \(k=\lceil 8m/3\rceil\) we have \(x=\lfloor m/3\rfloor/m\). For \(m\ge8192\) this lies in the range of Corollary~\ref{cor:lll}, and Theorem~\ref{thm:oneshot} makes success exponentially unlikely, uniformly over retention rules. Success is still possible: the proposals could form an optimal coloring, which a rule could retain in full. The product obstruction concerns these vertex events and dependency graphs containing the five bag cliques. It says nothing about correlated proposals, several rounds, different bad events or a stronger completion test.

\section{Simultaneous equality}\label{sec:verify}

The finite examples and rational bounds on \(x_*\) can be checked with the accompanying \texttt{verify.py}. The general arguments do not depend on these checks.

The gap between \(D-\lfloor g/3\rfloor\) and \(D-\lfloor g/2\rfloor\) brings us back to the two incidence counts. In Remark~\ref{rem:sharp} the same two endpoint weights contribute to every pentagon in the chain. In a recording tree, each omission must also supply the targets in its row. Can a chain with nearly maximal total excess coexist with nearly minimal row counts in the stored states? A restriction linking the two would use information absent from the abstract tree inequality.

\section*{Formalization}
An accompanying Lean~4 archive (\texttt{OneThirdReedBound.tar.gz}) formalizes the numbered theorems, lemmas, and corollaries of this paper directly against Mathlib's chromatic number definition (\texttt{SimpleGraph.chromaticNumber}), with no lower bound on the maximum degree. The archive's \texttt{SCOPE.md} maps each numbered statement to its Lean declaration and records the kernel-checked export and replay instructions.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}